\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  english,
  11pt,
  a4paper,
]{article}
\usepackage{xcolor}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\ifLuaTeX
\usepackage[bidi=basic,shorthands=off]{babel}
\else
\usepackage[bidi=default,shorthands=off]{babel}
\fi
\ifLuaTeX
  \usepackage{selnolig} 
\fi
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{graphicx}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Low-dissipation barrier control with equilibrium occupancy compensation},
  pdfauthor={Rongzhen Dai},
  pdflang={en},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}
\newtheorem{theorem}{Theorem}\newtheorem{proposition}[theorem]{Proposition}
\title{Low-dissipation barrier control with equilibrium occupancy compensation}
\author{Rongzhen Dai}
\date{}

\begin{document}
\maketitle

\begin{center}
Independent Researcher, Yangzhou, China\\
\href{mailto:dairongzhen3@gmail.com}{dairongzhen3@gmail.com}\\
ORCID: \href{https://orcid.org/0009-0005-7165-0080}{0009-0005-7165-0080}
\end{center}

\section{Abstract}\label{abstract}

Two Brownian double wells with the same equilibrium position distribution and occupancy correlation time can require different work under weak periodic barrier driving.
Within-well equilibrium measurements give a tilt adjustment that preserves equilibrium populations to first order.
At 2 mHz in an optical-trap model, a coupled slow coordinate raises compensated work per cycle by 33\% over matched uniform slowing.
The savings relative to each model's fixed-tilt cost differ by 0.68 percentage points.
In finite-record simulations, absolute work rejects the specified time rescaling more often than the savings ratio.
For reversible overdamped dynamics, cosine-weighted force covariance integrals over a half period and a full period bracket friction at the driving frequency within a factor of \(9/8\) in each fixed direction with positive friction.
With a fixed multiplicative correction, an estimate from 32 continuous force averages over one period has worst relative bias in expectation below 8.03\%, close to the 7.8759\% lower bound for fixed nonnegative sums of squared projections that remove constant offsets.
At fixed nonzero harmonic coupling, the least-dissipative tilt leaves a positive friction term proportional to the inverse hidden mobility as that mobility tends to zero, with frequency taken to zero first.

\textbf{Keywords} Brownian motion, colloidal dynamics, thermodynamic friction, viscoelasticity, optical tweezers

\section{1. Barrier control and population control}\label{barrier-control-and-population-control}

A particle trapped in a double well can have the same equilibrium position histogram in two liquids. Once the barrier and tilt controls have been calibrated, equilibrium measurements within the two wells determine the tilt adjustment that keeps their populations fixed to first order. This condition fixes the derivative of the equilibrium population along the control path. The instantaneous population can lag during a drive. The dissipated work also depends on how quickly the particle and its surroundings can relax. We address two decisions for the same trap: whether the calibrated tilt is worth applying to save work, and whether a one-coordinate model with its clock fitted to the occupancy correlation time can predict the cost of changing the barrier. This time is the integral of the normalized autocorrelation of the right-well indicator. The first concerns control; the second concerns the adequacy of the dynamical reference.

Experiments on tunable Brownian double wells distinguish interwell redistribution from intrawell relaxation {[}1,2{]}. Gavrilov and Bechhoefer varied the order of barrier lowering and well reshaping to expose irreversibility in cycles that were slow on the intrawell scale and fast on the interwell scale {[}1{]}. Zhong and DeWeese studied minimum-work tilt protocols at fixed barrier parameter in a quartic double well and allowed relaxation to the target equilibrium after driving {[}3{]}. Blaber and Sivak designed lower-dissipation barrier-crossing protocols in a model that varies the center and stiffness of a harmonic trap {[}4{]}. We consider a local control objective. At a prescribed rate of barrier change and a given residual tilt, how accurately must the tilt be compensated to avoid the added interwell cost?

The Fisher metric measures static sensitivity through the equilibrium variance of the energy derivative along a control direction, with energy in thermal units. Thermodynamic friction also depends on how long the force fluctuations persist {[}5,6{]}. We compare three directions at the same biased equilibrium: changing the barrier at fixed tilt, minimizing the force variance, and adjusting the tilt to hold the equilibrium populations fixed. In one coordinate, a specified friction ceiling then sets a tolerance on the tilt correction.

A slowly responding environment can leave the equilibrium position distribution unchanged. Drozdov and Talkner used a symmetric double well coupled to a slow harmonic coordinate to determine relaxation rates {[}7{]}, and Ginot et al.~used the same type of coupling to explain measured waiting times between crossings {[}8{]}. Lavacchi et al.~calculated mean first-passage times from a well to the barrier top in asymmetric double wells with memory {[}9{]}. We follow a complementary observable: the excess work caused by a change in barrier height. At a fixed equilibrium distribution, the same tilt correction can eliminate the first-order shift in well populations while still driving the slow coordinate. The residual work depends on how that coordinate relaxes.

For the control decision at a nonzero frequency, the measured
force correlations must resolve the saving relative to fixed tilt. We show that the first half of an oscillation
and the full oscillation weight each relaxation mode differently.
At the driving frequency, the friction matrix for the barrier and tilt forces determines the costs of fixed-tilt and compensated driving. Their ratio can therefore be bounded jointly. Unlike Schwarzl's approximations from logarithmically spaced relaxation
data {[}10{]}, the inputs here are two finite-lag force covariance integrals.
We map these integrals to the degree-two matrix moment conditions of
Fritzsche et al.~{[}11{]} and derive a bounded range of possible cycle losses. In the optical-trap model
this range can decide whether the saving exceeds a specified target,
even when truncation at the largest available lag gives the opposite
answer. We also quantify how errors in those two integrals affect
the decision.

For the second decision, suppose the fitted clock predicts the
wrong absolute cost but both barrier directions are affected
by a similar factor. The fraction saved then changes little.
Either absolute barrier reading can test this low-frequency
prediction, without requiring compensation. Equilibrium spectral bounds
based on asymptotic values {[}12{]}, minimum-bias tapers based on local
spectral bias {[}13{]}, and finite-duration corrections in noise
spectroscopy {[}14{]} address different measurement inputs or error criteria.
Here the duration is fixed to one period. We derive a worst relative
expectation-bias limit over positive relaxation spectra for fixed
nonnegative sums of squared force projections with zero-integral weights, construct a
reading close to this limit, and test the choice of observable on
independent simulated trajectories. The same force measurements thereby
serve the two decisions, but testing the clock does not require the tilt
adjustment.

\section{2. Model and local dissipation}\label{model-and-local-dissipation}

Position \(x\) is in units of the unperturbed half-separation of the minima. Energy is in units of \(k_{\rm B}T\). Time is scaled so the diffusion coefficient is unity. Define
\[
U(x;B,h)=B u(x)-hx,\qquad u(x)=(x^2-1)^2,\qquad
p(x)=Z^{-1}e^{-U(x;B,h)} .
\]
Then \(B>0\) is the barrier at zero tilt and \(2h\) is the leading small-tilt well-energy difference. We define occupancy using the fixed dividing point \(x=0\). At nonzero tilt this point can differ from the potential maximum. In the coupled system, a surface of equal probability of reaching either well also depends on the dynamics and the definitions of the two well states. The indicator \(I_R=1_{\{x>0\}}\) has equilibrium mean \(P_R\). The reversible overdamped generator is \(L=\partial_x^2-U'(x)\partial_x\).

A direction with \(\alpha=dh/dB\) couples to \(f_\alpha=u-\alpha x\). Write \(\bar f=f-\langle f\rangle_p\). The Fisher variance per unit squared barrier increment is \(F[f]=\langle\bar f^2\rangle_p\). The slow-drive friction coefficient is
\[
\zeta[f]=\langle\bar f,(-L)^{-1}\bar f\rangle_p
=\int_0^\infty\langle\bar f(X_0)\bar f(X_t)\rangle_p\,dt .
\tag{1}
\]
To leading order for slow driving, \(P_{\rm ex}=\dot B^2\zeta[f_\alpha]\) {[}5{]}. In these units \(\zeta[f]/F[f]\) equals the integrated normalized autocorrelation time. The comparisons below use the same instantaneous \((B,h)\) and the same barrier velocity for the competing directions.

The one-dimensional Poisson equation \(-L\psi=\bar f\) with zero flux at infinity gives
\[
J_f(x)=\int_{-\infty}^{x}p(y)\bar f(y)\,dy,\qquad
\zeta[f]=\int_{\mathbb R}\frac{J_f(x)^2}{p(x)}\,dx .
\tag{2}
\]
Indeed, \(-p\psi'=J_f\), and the Dirichlet form \(\int p(\psi')^2 dx\) gives Eq. (2). This is the tangent cost from one-dimensional equilibrium transport {[}3{]}. Reciprocal probability density acts as a resistance to moving probability, as in the discrete formulation for reversible chains {[}15{]}. It can be large near the barrier.

Equation (2) also yields a local test. Let \(C=[-a,a]\), \(R_C=\int_C p^{-1}dx\), and \(d_C\) be the larger of the integrals of \(p|\bar f|\) over the two halves of \(C\). The friction contribution \(\zeta_C\) integrated over that interval satisfies
\[
R_C(|J_f(0)|-d_C)_+^2\ \le\ \zeta_C[f]\
\le\ R_C(|J_f(0)|+d_C)^2 .
\tag{3}
\]
Here \((z)_+=\max(z,0)\). The proof uses \(|J_f(x)-J_f(0)|\le d_C\) in the interval. For a barrier-only drive \(J_u(0)=\partial_B P_R\). Equation (3) bounds the part of the dissipation integral around the barrier from this population derivative. It does not require a spectral decomposition.

\section{3. Calibration without interwell crossings}\label{calibration-without-interwell-crossings}

Differentiating the equilibrium occupation gives \(\partial_B P_R=-\operatorname{Cov}_p(I_R,u)\) and \(\partial_h P_R=\operatorname{Cov}_p(I_R,x)>0\). The slope holding \(P_R\) fixed is
\[
\alpha_{\rm occ}
=\frac{\operatorname{Cov}_p(I_R,u)}{\operatorname{Cov}_p(I_R,x)}
=\frac{\langle u\rangle_R-\langle u\rangle_L}
       {\langle x\rangle_R-\langle x\rangle_L} .
\tag{4}
\]
The second equality uses \(\operatorname{Cov}_p(I_R,f)=P_R(1-P_R)(\langle f\rangle_R-\langle f\rangle_L)\). The relative occupation cancels from the ratio. The two measurements may therefore be taken separately in the conditional equilibrium distributions. A physical preparation must be checked against those restricted Gibbs distributions. Occupancy compensation sets \(J_{f_\alpha}(0)=0\) to first order in the control change. The wells can still rearrange internally and dissipate energy.

Near reflection symmetry, set \(m(B)=\langle x\rangle_{R,B,0}\). Because the restricted partition functions satisfy \(Z_L(B,h)=Z_R(B,-h)\), the log-odds of right occupation are \(2hm(B)+O(h^3)\) at fixed \(B\). Also \(m'(B)=-\operatorname{Cov}_{R,B,0}(x,u)\). Holding the log-odds constant gives
\[
\alpha_{\rm occ}
=h\,\frac{\operatorname{Cov}_{R,B,0}(x,u)}{\langle x\rangle_{R,B,0}}
+O(h^3).
\tag{5}
\]
This form uses a single-well covariance at symmetry and an independently calibrated small residual tilt. It replaces the difference of two nearly equal means in Eq. (4). In the positive-tilt examples below, raising the barrier increases the equilibrium occupation of the right well at fixed tilt, so a slight reduction in tilt restores the occupancy to first order.

For a dynamic reference let \(\zeta_{uv}=\langle\bar u,(-L)^{-1}\bar v\rangle_p\) with \(v=x\), and define \(\zeta_{uu}\) and \(\zeta_{vv}\) analogously. Completing the square gives
\[
\alpha_{\min}=\frac{\zeta_{uv}}{\zeta_{vv}},\qquad
\zeta[f_\alpha]=\zeta_{\min}+\zeta_{vv}(\alpha-\alpha_{\min})^2 .
\tag{6}
\]
This is the local friction optimum at fixed barrier velocity. The minimum-variance tilt instead uses \(\alpha_F=\operatorname{Cov}_p(u,x)/\operatorname{Var}_p(x)\). For a specified friction ceiling \(Z_{\max}\ge\zeta_{\min}\), Eq. (6) gives an exact allowed slope interval centered at \(\alpha_{\min}\) with radius \(\sqrt{(Z_{\max}-\zeta_{\min})/\zeta_{vv}}\).

\section{4. A physical tolerance for tilt}\label{a-physical-tolerance-for-tilt}

We evaluated Eq. (2) by quadrature and cross-checked the friction at fixed tilt and with occupancy compensation using a reversible finite-volume representation. Grid and spatial cutoff were varied. The Gaussian normalization check has \(U=x^2/2\) and \(f=x^4\). The centered fourth power is \(H_4+6H_2\) in the probabilist convention for Hermite polynomials, with variances 24 and 72 and corresponding rates 4 and 2, so \(F=96\) and \(\zeta=24/4+72/2=42\).

\begin{figure}[htbp]
\centering
\includegraphics[width=0.93\linewidth]{Fig1.pdf}
\caption{Left, low-frequency dissipation with three controls at \(h=0.05\), relative to the symmetric value at the same barrier. Right, finite-volume response to weak periodic driving at \(B=12\) and \(h=0.05\), relative to the symmetric value at each frequency. In the axis label, the occupancy correlation time \(\tau_R\) is the integrated normalized autocorrelation time of the right-well indicator at the biased point. The gray horizontal line marks the symmetric reference. The dotted curve adds to that reference the cosine transform of a single exponential in time, with decay time \(\tau_R\), scaled to the computed zero-frequency excess.}
\end{figure}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(B\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Fixed-tilt Fisher ratio
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Fixed-tilt friction ratio
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Friction with minimum-variance tilt
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Friction with occupancy compensation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(h\) at doubled fixed-tilt friction
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
8 & 0.999785 & 1.06684 & 1.00405 & 0.99926 & 0.19827 \\
12 & 0.999874 & 2.73387 & 1.15187 & 0.99953 & 0.03794 \\
16 & 0.999912 & 54.8675 & 6.11980 & 0.99966 & 0.00680 \\
\end{longtable}
}

\textbf{Table 1.} Ratios compare with the corresponding \(h=0\) barrier-only response at the same \(B\). The ratio columns use \(h=0.05\). The last column instead solves \(\zeta[u](B,h)=2\zeta[u](B,0)\).

At \(B=12\), the uncompensated coefficient rises from \(2.82\times10^{-5}\) to \(7.70\times10^{-5}\). With \(a=1/\sqrt{2B}\), approximately \(53\%\) of the full friction integral lies in the barrier interval in Eq. (3). The lower bound from Eq. (3), using the flux at the divider, accounts for at least \(44\%\) of the full friction integral at this operating point. At \(B=16\) the two fractions are approximately \(82\%\) and \(81\%\). These are rounded grid evaluations for the stated interval.

At \(B=12\), the occupancy and friction-optimal slopes are \(-8.0711\times10^{-5}\) and \(-8.0690\times10^{-5}\), respectively. At \(B=16\) they are \(-4.24431\times10^{-5}\) and \(-4.24427\times10^{-5}\). Thus occupancy compensation nearly attains the local friction minimum in these examples. For a ceiling of \(1.10\,\zeta[u](B,0)\), the slope can deviate from \(\alpha_{\rm occ}\) by approximately \(1.94\times10^{-5}\) in either direction at \(B=12\), and \(1.83\times10^{-6}\) at \(B=16\). The minimum-variance tilt exceeds the friction ceiling at both barriers.

\subsection{4.1 High-barrier estimate}\label{high-barrier-estimate}

The substitution \(y=x^2-1\) in the right-half partition integral gives \(m(B)=1-3/(16B)+O(B^{-2})\) from the expansion of \((1+y)^{-1/2}\). Expanding the differentiated integrals then gives \(\partial_B P_R\simeq 3h/(32B^2)\) at small \(h\). The quadratic expansion at the barrier gives its integrated resistance \(R\simeq\pi e^B/(\sqrt2 B)\). In either well the curvature is \(8B\) and the leading quadratic part of the conjugate force decays at rate \(16B\), giving \(\zeta_0\simeq 1/(32B^3)\). Balancing \(R(\partial_B P_R)^2\) with \(\zeta_0\) estimates the doubling bias
\[
h_\times(B)\simeq\sqrt{\frac{32\sqrt2}{9\pi}}\, B e^{-B/2}.
\tag{7}
\]
This approximation uses large \(B\) and a bias on the scale at which barrier and intrawell losses compete. It gives \(0.18537\), \(0.03763\), and \(0.00679\) at \(B=8,12,16\). Table 1 evaluates the thresholds directly. Equation (7) sets the scale of the tolerance. The differences from Table 1 show the accuracy of this asymptotic estimate at the three tabulated barriers.

\section{5. Precision and frequency range of the calibration}\label{precision-and-frequency-range-of-the-calibration}

Separate equilibration avoids waiting for crossings and still leaves a precision problem. With \(\langle x\rangle_R-\langle x\rangle_L\) independently calibrated, the required precision on the difference of the two \(u\)-means in Eq. (4) is the slope tolerance times that separation. For equal independent sample counts, the variance of the difference is the sum of the conditional variances divided by the sample count in each well. For Eq. (5), a delta-method estimate uses the influence function of a covariance divided by a mean. The one-well estimates in Table 2 assume an independently calibrated residual tilt \(h\) at the operating point and deduct the small-tilt approximation error from the slope tolerance. Propagate the uncertainty in the calibrated tilt and in the estimated ratio of the one-well covariance to the mean position through Eq. (5), and compare their combined slope uncertainty with the allowed interval from Eq. (6). The sample counts describe the equilibrium sampling step after tilt calibration.

\begin{center}
\begin{minipage}{\linewidth}
\centering\small
\begin{tabular}{@{}rccc@{}}
\toprule
\shortstack{\(B\) at\\\(h=0.05\)} & \shortstack{Approximation\\error in Eq.\ (5)} &
\shortstack{Two-well difference,\\per well} & \shortstack{One-well covariance\\at symmetry} \\
\midrule
12 & \(2.16\times10^{-9}\) & \(2.00\times10^7\) & \(6.79\times10^3\) \\
16 & \(7.23\times10^{-10}\) & \(1.21\times10^9\) & \(2.81\times10^5\) \\
\bottomrule
\end{tabular}
\par\smallskip\raggedright
\textbf{Table 2.} Independent sample equivalents for a nominal \(95\%\) normal-approximation half-width under the \(10\%\) friction ceiling. The one-well counts assume independently calibrated \(h\) and exclude the measurements needed to calibrate it. In trajectory data, the correlation times of the mean and covariance estimators determine the effective sample sizes.
\end{minipage}
\end{center}

At \(B=12\), the estimates quantify the calibration effort for the one-coordinate model in the high-barrier regime. The conditional covariance gives a way to determine the slope while the particle equilibrates within one well.

For an infinitesimal harmonic modulation, mean dissipative power is \((\delta B\,\omega)^2\zeta(\omega)/2\) to leading order, where \(\zeta(\omega)=\int_0^\infty\operatorname{Cov}(f_\alpha(X_t),f_\alpha(X_0))\cos(\omega t)\,dt\). We evaluated this using two resolutions of the finite-volume resolvent. At \(B=12\) and \(h=0.05\), the fixed-tilt coefficient is \(2.717\), \(1.867\), and \(1.017\) times its symmetric value at \(\omega\tau_R=0.1,1,10\), respectively. Here \(\tau_R\) is the integrated normalized correlation time of the right-well indicator at the biased point. With compensation, the three ratios remain about \(0.9995\). The excess falls by roughly half around \(\omega=\tau_R^{-1}\). This high-barrier calculation identifies the frequency scale of the excess from exchange between wells. The optical-tweezer experiment proposed in Sec. 6 uses a lower barrier and sets its frequency band from separate calibration records.

\section{6. When a hidden slow coordinate erodes the savings}\label{when-a-hidden-slow-coordinate-erodes-the-savings}

\subsection{6.1 Fixed occupancy and hidden relaxation}\label{fixed-occupancy-and-hidden-relaxation}

A marginal histogram can calibrate the compensating tilt even when the dynamics contain an additional slow coordinate. Consider the joint potential
\[
V(x,y)=U(x;B,h)+\frac{\kappa}{2}(y-cx)^2 .
\tag{8}
\]
The two overdamped coordinates share unit temperature. The mobility of \(x\) is one and the mobility of \(y\) is \(\nu>0\). The coupling \(c\) and stiffness \(\kappa>0\) remain fixed as the controls \(B,h\) change. Integrating out \(y\) multiplies \(e^{-U}\) by a constant, so the equilibrium distribution of \(x\) and the slope in Eq. (4) are identical to their one-coordinate values. The compensation sets the first-order change of \(P_R\) to zero. Changes in the shape of the position distribution within the wells can still shift the hidden marginal \(p_Y\).

For a centered visible force \(f(X)\), define \(g_f(y)=\mathbb E[f(X)\mid Y=y]\) at joint equilibrium \(\pi\). Along the direction \(dh=\alpha\,dB\), define the centered force \(f=(u-\alpha x)-\langle u-\alpha x\rangle_\pi\). The derivative of \(\log p_Y(y)\) with respect to \(B\) along that direction equals \(-g_f(y)\). Thus \(g_f\) measures how strongly the control perturbs the hidden equilibrium distribution. Conditional expectations and marginal free energies have been used to describe reduced diffusion and anisotropic reaction rates {[}16,17{]}. For the symmetric case of Eq. (8) with \(h=0\) and \(c=1\), Drozdov and Talkner used the effective dynamics in \(y\) to determine slow relaxation rates {[}7{]}. Here the source for the slow response is the conditional mean of the driven force.

Let \(A_\nu\) be the negative joint generator and \(A_Y\) the negative generator of the reversible one-dimensional diffusion with stationary density \(p_Y\) and unit mobility. \begin{proposition}[Residual friction at small hidden mobility]\label{prop:hidden-mobility} In the overdamped model of Eq.~(8), take frequency to zero at each fixed \(\nu>0\). For a square-integrable centered visible force \(f(X)\), the zero-frequency friction \(\zeta_\nu[f]=\langle f,A_\nu^{-1}f\rangle_\pi\) satisfies
\[
\lim_{\nu\downarrow0}\nu\zeta_\nu[f]=\mathcal H[f],
\qquad
\mathcal H[f]=\langle g_f,A_Y^{-1}g_f\rangle_{p_Y}.
\tag{9}
\] If \(c\ne0\), the limiting friction matrix on the centered barrier and tilt forces is positive definite. Minimizing over the tilt at a fixed nonzero barrier velocity therefore leaves a strictly positive coefficient of \(1/\nu\). \end{proposition}
At reflection symmetry (\(h=0\)), changing the barrier reshapes both wells in the same way. The conditional force \(g_{\bar u}(y)\) is even in \(y\), whereas changing the tilt gives an odd force \(g_{\bar x}(y)\). The hidden dynamics preserve this symmetry, so the two responses are orthogonal in Eq. (9). At \(h=0\), varying the local tilt slope cannot cancel the even contribution to the slow-limit friction.

The limit takes frequency to zero at each fixed \(\nu>0\), then decreases \(\nu\). Equation (9) follows from the Dirichlet variational formula for the inverse generator {[}18{]}. For \(\nu\zeta_\nu[f]\), the gradient penalties are \(\nu^{-1}\|\partial_x \phi\|_\pi^2+\|\partial_y \phi\|_\pi^2\) on the centered trial function \(\phi\), with linear term \(2\langle f,\phi\rangle_\pi\). Trials depending only on \(y\) give the lower bound \(\mathcal H[f]\). Under the linear change to \((x,y-cx)\) the joint law is a product of a confining quartic and a Gaussian, which gives a joint Poincaré bound and, by restricting to \(y\)-only functions, a marginal one. The maximizing functions are uniformly bounded in \(H^1(\pi)\) for \(0<\nu\le1\), with \(\|\partial_x \phi\|_\pi^2=O(\nu)\). Their weak limits depend on \(y\) alone. The source then pairs with \(g_f\), and weak lower semicontinuity of the gradient penalty gives the matching upper bound.

For \(c\ne0\), \(p_Y g_f\) is the convolution of a Gaussian with the pushforward of \(p_X(x)f(x)\,dx\) by \(x\mapsto cx\). The Gaussian has a nonvanishing Fourier transform, so \(g_f=0\) implies \(f=0\). Consequently \(\mathcal H[f]\) is positive for every nonzero centered visible force. Polarization gives the limiting two-control friction matrix, which is positive definite on the independent centered forces \(u\) and \(x\). Its strictly positive Schur complement means that even the friction-optimal tilt at fixed barrier velocity leaves a term of order \(1/\nu\). In this model a single choice of tilt cannot keep the entire hidden equilibrium distribution fixed while the barrier changes.

\subsection{6.2 Retained savings and a high-barrier example}\label{retained-savings-and-a-high-barrier-example}

Compare fixed tilt and occupancy compensation at the \textbf{same biased equilibrium}. Write \(S_\nu\) for the relative reduction in friction, \(S_{\rm 1D}>0\) for the corresponding prediction from the one-coordinate model, and \(Q_\nu\) for the fraction of that prediction retained.
\[
S_\nu=1-\frac{\zeta_\nu[\overline{u-\alpha_{\rm occ}x}]}{\zeta_\nu[\bar u]},
\qquad Q_\nu=\frac{S_\nu}{S_{\rm 1D}} .
\tag{10}
\]
In the slow limit the friction ratio approaches \(\mathcal H[\overline{u-\alpha_{\rm occ}x}]/\mathcal H[\bar u]\). Hidden relaxation erodes most of the predicted saving when it dominates the friction in both directions and the two hidden contributions are close. In particular, if their ratio exceeds \(1-S_{\rm 1D}/2\), then \(Q_\nu<1/2\) for sufficiently small \(\nu\). The comparison weights the hidden force response by its relaxation through \(A_Y^{-1}\).

For \(B=12\), \(h=0.05\), and \(c=\kappa=1\), the one-coordinate model predicts a \(63.4\%\) reduction. On two reversible finite-volume grids the fraction retained reaches \(1/2\) near \(\nu=0.0351\) in \([0.01,0.1]\), where the saving is about \(31.7\%\) of the fixed-tilt friction. It reaches \(1/10\) near \(\nu=0.00374\) in \([0.001,0.01]\). A design target of halving the fixed-tilt friction corresponds to \(S_\nu=1/2\), reached near \(\nu=0.130\) in \([0.1,1]\). These crossings apply to the stated operating point and coupling.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2727}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3636}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Model or relative hidden mobility
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Friction saved, \(100S_\nu\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Fraction of one-coordinate saving retained, \(100Q_\nu\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
One coordinate & \(63.44\%\) & \(100\%\) \\
\(\nu=1\) & \(61.51\%\) & \(96.97\%\) \\
\(\nu=0.1\) & \(47.00\%\) & \(74.08\%\) \\
\(\nu=0.01\) & \(14.18\%\) & \(22.34\%\) \\
\(\nu=0.001\) & \(2.11\%\) & \(3.33\%\) \\
\(\nu\downarrow0\) & \(1.00\%\) & \(1.57\%\) \\
\end{longtable}
}

\textbf{Table 3.} Fractional reductions in zero-frequency friction relative to fixed tilt at the same bias and barrier velocity. The last row uses independent one-dimensional quadrature for Eq. (9). A coupled harmonic model with known friction and a decoupled quartic model were used as numerical controls.

The size and even the direction of the change in saving depend on the operating point. At a lower barrier \(B=2.1\), with \(P_R=0.65\), \(c=1\), \(\kappa\simeq9.95\) and \(\nu\simeq0.131\), the calculated zero-frequency saving rises slightly on coupling the coordinate, from about 6.1\% to 6.8\%. The reduction at \(B=12\) therefore describes a specific regime. The ratio following Eq. (10) gives a criterion for losing more than half of the one-coordinate saving as the hidden mobility becomes small.

At \(\nu=0.001\), the compensation saves only \(2.11\%\) of the fixed-tilt friction, and the compensated coefficient is \(2.40\times10^{-3}\), about 85 times the one-coordinate compensated value. Measuring the two absolute coefficients as well as their ratio distinguishes a small saving at high residual dissipation from a small saving in an already low-dissipation regime.

For \(B=12\), \(h=0.05\), and \(c=\kappa=1\), take the zero-frequency limit before reducing \(\nu\). In this order, the tilt that minimizes the leading friction coefficient has slope \(-8.3843\times10^{-5}\), close to the occupancy-compensating slope \(-8.0711\times10^{-5}\). Even with the optimal tilt, about \(99.0\%\) of the fixed-tilt coefficient of \(1/\nu\) remains. Figure 2 shows how the occupancy-compensation saving approaches its slow-limit value.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.76\linewidth]{Fig2.pdf}
\caption{Saving \(100S_\nu\) relative to fixed tilt at the same state and barrier speed, with \(B=12\), \(h=0.05\), and \(c=\kappa=1\). Symbols are archived finer-grid results. The dashed and dotted lines mark the one-coordinate benchmark and the slow limit from Eq. (9), respectively.}
\end{figure}

\subsection{6.3 Measuring the work saved with optical tweezers}\label{measuring-the-work-saved-with-optical-tweezers}

A lower-barrier experiment can measure how much work occupancy compensation saves within the frequencies accessible to the trap, and how much more could be saved by choosing the tilt for minimum dissipation. Use the same trap, bead type, and temperature in a Newtonian liquid (N) and a viscoelastic liquid (VE). Match the calibrated equilibrium position distributions and short-time diffusion over a resolved range of lags. Use the same fixed dividing point \(x=0\) in both liquids. A starting point in the quartic model is \(B_0\simeq5.5\) and \(P_R\simeq0.65\). Vary the barrier and tilt separately to calibrate their energy derivatives. Use separate calibration records to estimate \(\alpha_{\rm occ}\) from Eq. (4) and check that this adjustment leaves the measured occupancy unchanged to first order within the calibration uncertainty.

Compare \(B(t)=B_0+\delta B\cos(\omega t)\) at fixed \(h=h_0\) and with \(h(t)=h_0+\alpha_{\rm occ}[B(t)-B_0]\). At accessible frequencies, measure \(W_{\rm cyc}=\oint[u(X_t)\,dB-v(X_t)\,dh]\) in periodic steady state, where \(u=\partial_B U\) and \(v=-\partial_h U\) are the calibrated energy derivatives (\(v=x\) in the quartic model). Use matched amplitudes and repeat at a smaller amplitude to check quadratic work scaling. For each liquid and direction \(i={\rm fixed},{\rm occ}\), the linear-response dissipation coefficient and saving are
\[
\zeta_i(\omega)=\lim_{\delta B\to0}
\frac{\langle W_{{\rm cyc},i}\rangle}{\pi\omega(\delta B)^2},
\qquad
S(\omega)=1-\frac{\zeta_{\rm occ}(\omega)}{\zeta_{\rm fixed}(\omega)} .
\tag{11}
\]

The same stationary trajectories in each liquid give the friction for both directions and for any nearby tilt slope. Hold the trap fixed and evaluate \(u\) and \(v\) together along every trajectory. Their two autospectra and the symmetrized cross-spectrum give \(Z_{uu}(\omega)\), \(Z_{vv}(\omega)\), and \(Z_{uv}(\omega)\). In the units of Sec. 2, these entries are the cosine transforms of the symmetrized equilibrium time covariances; for energy derivatives in physical units, divide by \(k_{\rm B}T\). Choose a common frequency band from independent occupancy and instrument-drift records. The candidate band is \(0.5\)--\(2.0\,\mathrm{mHz}\). Average the entries uniformly over physical frequency to obtain \(\bar Z\). In each liquid report the absolute fixed-tilt and occupancy-compensated coefficients and the saving \(S=1-\bar\zeta_{\rm occ}/\bar\zeta_{\rm fixed}\). Take the ratio after band averaging. At an individual frequency, the unaveraged coefficients give the predicted work per cycle through Eq. (11). The band-averaged ratio summarizes the saving across the selected band.

\subsubsection{6.3.1 Least-dissipative tilt from the same trajectories}\label{least-dissipative-tilt-from-the-same-trajectories}

For a single tilt slope over the band, the estimated friction is \(\bar Z_{uu}-2\alpha\bar Z_{uv}+\alpha^2\bar Z_{vv}\). When \(\bar Z_{vv}\) is resolved and positive, Eq. (6) gives
\[
\alpha_{\min}=\frac{\bar Z_{uv}}{\bar Z_{vv}},
\qquad
\zeta_{\min}=\bar Z_{uu}-\frac{\bar Z_{uv}^2}{\bar Z_{vv}} .
\tag{12}
\]
Fit the slope on part of the trajectory collection and evaluate it, held fixed, on independent runs reserved from that same collection. Compare its friction with that of \(\alpha_{\rm occ}\) on the reserved runs. This gives an uncertainty interval for any additional saving at the same barrier amplitude. Report the signed slope difference as well. Resample the two forces together by runs or by long time blocks so that their cross-spectrum and the paired comparison are preserved. Propagate uncertainties from trap calibration and slope estimation. The optimization therefore uses the same pair of measured forces in each liquid throughout.

\subsubsection{6.3.2 Record length and the comparison between liquids}\label{record-length-and-the-comparison-between-liquids}

The band-averaged savings \(S_{\rm N}\) and \(S_{\rm VE}\) answer how much the control saves in each liquid. The signed difference \(S_{\rm N}-S_{\rm VE}\) tests whether the saving is smaller in the viscoelastic liquid. With \(S_{\rm N}>0\), the contrast \(S_{\rm N}/2-S_{\rm VE}\) tests whether more than half of the Newtonian saving is lost. An interval above zero supports the corresponding claim, while the intervals for the individual savings establish what performance the measurement resolves.

For the candidate trap and band, time and coupling scales from the double-well experiment of Ginot et al.~{[}8{]} give a model time unit of about \(4.70\,\mathrm{s}\) and coupled-model parameters \(c=1\), \(\kappa\simeq9.95\), and \(\nu\simeq0.131\). The model predicts about \(19\%\) saving in the Newtonian model and \(5\%\) in the coupled model. For their direct contrast, the independent-bin estimate gives a standard error of about seven percentage points with 15 hours per liquid. An estimate that includes correlations between Fourier bins from 3-hour Hann-windowed blocks gives about 52 hours per liquid to detect a reduction and about 231 hours per liquid to establish loss of more than half, at the model effect sizes. These are planning estimates using locally flat Gaussian spectra, a two-sided \(95\%\) interval, and approximately \(80\%\) power. Use the early records to measure drift and update the uncertainty for the actual trap. Online Resource 1 gives the assumptions and the corresponding archived numerical outputs.

\subsubsection{6.3.3 Uniform slowing as a secondary comparison}\label{uniform-slowing-as-a-secondary-comparison}

Fit one rate multiplier \(r=\tau_{R,{\rm N}}/\tau_{R,{\rm VE}}\) from independent occupancy records. Under uniform slowing, the Newtonian force covariances become \(C_{\rm N}(rt)\), and the reference spectrum is
\[
Z_{\rm slow}(\omega)=r^{-1}Z_{\rm N}(\omega/r).
\tag{13}
\]
Uniform slowing leaves the zero-frequency saving unchanged and can shift the saving in a finite band. Compare the absolute spectra with the reference only over frequencies resolved after rescaling, using the same calibrated control directions and propagating uncertainty in \(r\). A resolved discrepancy tests the adequacy of the occupancy-calibrated one-coordinate reference for work prediction over that band. The short-time diffusion match supplies a separate constraint: a rate multiplier extended to all time scales would also change the short-time diffusivity. That check alone does not quantify the low-frequency work error.

At the candidate operating point, uniformly slowing the Newtonian model moves the predicted band saving from about \(19\%\) to \(7\%\); the coupled model gives about \(5\%\). The two-percentage-point difference sets the scale of the secondary test. The 52- and 231-hour estimates concern the direct comparison of the two liquids and do not specify a record length for resolving this smaller difference.

To infer zero-frequency savings from a finite measurement, resolve the low-frequency plateaus and bound the contribution of slower modes below the band. To test the \(1/\nu\) law in Eq. (9), vary the independently calibrated hidden mobility at fixed equilibrium distribution and coupling, verify the low-frequency condition at each setting, and test whether \(\nu\zeta_{\min}\) approaches a positive plateau.

A \href{https://doi.org/10.5281/zenodo.23654633}{companion preprint (Zenodo 23654633)} bounds the integrated normalized autocorrelation time of the undriven position \(x\) from one scalar Poisson problem. Here the shared two-coordinate dynamics test a control choice. At equal barrier velocity we compare the time-integrated force fluctuations of \(u\) and \(u-\alpha_{\rm occ}x\) and their associated cycle work. The position correlation time and the dissipation saved by tilt compensation therefore answer different measurement questions.

\section{7. What can one period of equilibrium correlations tell us?}
\label{finite-lag}

Consider an experiment with a specified modulation frequency. A direct
estimate of friction integrates a force covariance against a cosine.
Simply stopping at one period can put the estimated saving on the
wrong side of a design target. The half-period integral, available
from the same records, supplies the missing constraint. Throughout
this section one period refers to the largest \emph{lag} used to
estimate a covariance. Many periods or independent records may be
needed to estimate it accurately.

\subsection{7.1 Two integrals and bounds on the full response}

Schwarzl [10] developed error-bounded approximations to dynamic moduli
from logarithmically spaced relaxation data and showed why the loss modulus
is sensitive to unmeasured short-time contributions. For the same positive
relaxation spectrum, the loss-modulus kernel is \(\omega\) times the friction
kernel. Here the inputs are instead two finite-lag integrals of equilibrium
force covariances. They provide joint bounds on the friction matrix and hence
on the cost ratio for two control directions.

Let \(C(t)\) be the equilibrium covariance matrix of the two centered
forces \(u,v\) of Sec.~6.3, in thermal units. Assume that the full
dynamics, including any hidden coordinates, have a reversible
continuous-time Markov generator self-adjoint in the equilibrium
inner product. The measured coordinate need not be Markovian. Take
square-integrable forces with no projection on stationary modes.
The spectral theorem gives
\(C(t)=\int_{(0,\infty)} e^{-\lambda t}\,d\mu(\lambda)\)
with a positive semidefinite matrix measure. At \(\omega>0\), put
\[
 K_j=\int_0^{j\pi/\omega} C(t)\cos(\omega t)\,dt\quad(j=1,2),
 \qquad
 Z_\omega=\int_{(0,\infty)}
 \frac{\lambda}{\lambda^2+\omega^2}\,d\mu(\lambda).
 \tag{14}
\]
Here \(Z_\omega\) is the full friction matrix. Write \(D=2K_1-K_2\),
and use matrix order, so an inequality holds for every real control
direction. \begin{theorem}[Sharp finite-frequency friction bounds]\label{thm:two-integrals} Under the assumptions above, at fixed \(\omega>0\) and on the range of \(K_1\),
\[
 L=K_1 D^{-1}K_1\ \preceq\ Z_\omega\ \preceq\
 U_*=\frac{K_1+K_2}{2}\ \preceq\ \frac{9}{8}\,L .
 \tag{15}
\]
All the matrices vanish on the orthogonal complement. Given these two exact integrals in the stated exponential-mixture class, the closure of the set of attainable matrices \(Z_\omega\) is exactly \([L,U_*]\) in matrix order. \end{theorem}
\(9/8\) bounds the ratio of the two friction limits for a fixed
direction. It does not bound the relative error in a small saving.

To see why the two limits are close, set \(r=e^{-\lambda\pi/\omega}\),
\(s=1+r\), and write \(dZ=\lambda\,d\mu/(\lambda^2+\omega^2)\).
Integration of a single exponential gives
\(K_1=\int(1+r)\,dZ\) and \(K_2=\int(1-r^2)\,dZ\).
Thus \(Z_\omega,K_1,D\) are the zeroth, first and second matrix
moments on \(1<s<2\). The degree-two Hausdorff conditions
[11, Theorem 2.4] here follow directly from
\[
 \begin{pmatrix} Z_\omega & K_1 \\ K_1 & D\end{pmatrix}
 =\int\begin{pmatrix}1&s\\s&s^2\end{pmatrix}\otimes dZ
 \succeq0,\qquad
 2(U_*-Z_\omega)=\int (s-1)(2-s)\,dZ\succeq0 .
\]
In the block integral each scalar coefficient multiplies \(dZ\).
The Schur complement gives the lower bound. Under congruence by
\(K_1^{-1/2}\) the two limits become \(T^{-1}\) and \((3I-T)/2\),
where \(T=K_1^{-1/2}DK_1^{-1/2}\). Its eigenvalues \(t\) lie in
\((1,2)\), and \(t(3-t)/2\le9/8\), with equality for a single
relaxation rate giving \(r=1/2\).

At a single frequency, given only \(K_1,K_2\) in the exponential
mixture class, the closure of the attainable set is exactly
\([L,U_*]\) in matrix order. Every finite positive rate contributes
a strictly positive scalar factor to the upper gap, so \(U_*\)
itself is a limiting value on the active range.
For sufficiency suppose \(Z-L\) is positive semidefinite
and \(U_*-Z\) is positive definite on this range. Define
\(P=Z^{-1/2}K_1 Z^{-1/2}\) and \(W=Z^{-1/2}DZ^{-1/2}-P^2\).
The two moment conditions give
\(0\preceq W\prec(P-I)(2I-P)\), hence \(I\prec P\prec2I\).
For \(R=W^{1/2}\) choose \(J\) strictly between
\(I+R(P-I)^{-1}R\) and \(2I-R(2I-P)^{-1}R\).
Such a choice exists because the sum of the two inverse factors
is \([(P-I)(2I-P)]^{-1}\). By Schur complements,
\(\left(\begin{smallmatrix}P&R\\R&J\end{smallmatrix}\right)\)
has spectrum in \((1,2)\). Compress its spectral projections to the
first block and apply congruence by \(Z^{1/2}\). The resulting
weights have moments \(Z,K_1,D\). Each eigenvalue \(s\) corresponds
to a finite positive rate \(-\omega\log(s-1)/\pi\).
For any boundary point \(Z\) of the closed interval,
\((1-\delta)Z+\delta L\) has a strictly positive upper gap
for \(0<\delta\le1\), since \(U_*-L\) is positive definite
on the active range. Additional information such as
\(C(0)\) or a specified potential can narrow this interval.

A fixed estimate based on the two exact integrals is
\(\widehat Z_\omega=8(K_1+K_2)/17\). For each relaxation mode its ratio to
the full response is \(8(2+r-r^2)/17\), where \(r=\exp(-\lambda\pi/\omega)\).
Thus
\[
 \frac{16}{17} Z_\omega\preceq\widehat Z_\omega
 \preceq\frac{18}{17}Z_\omega .
\]
The worst relative bias of \(1/17\) (about \(5.88\%\)) is optimal even
among deterministic estimates using only the two exact integrals in this
class. For scalar inputs \(K_1=1,K_2=1/2\) in fixed units, the attainable
response includes \(2/3\) and can approach \(3/4\), by the preceding result.
Any common estimate has a worst relative error of at least
\((3/4-2/3)/(3/4+2/3)=1/17\). Additional information about the relaxation
spectrum can improve this bound. The result concerns exact covariance
integrals, not sampling errors or the nonnegative squared-projection
estimates studied in Sec.~8.2.

The two integrals determine a sharp interval for friction at the driving frequency. An upper bound at zero frequency requires separate information about slow modes. In the scalar
case, normalizing \((1+r)dZ\) by \(K_1\) fixes the mean of \(r\) at
\(1-K_2/K_1\). One can move a small fixed probability towards
\(r=1\) and adjust a second atom to preserve this mean. The zero-frequency
friction \(\int (1+\omega^2/\lambda^2)dZ\) then diverges along the
sequence. The same pair of integrals at a fixed nonzero frequency is therefore compatible with
arbitrarily large zero-frequency friction in this class.

\subsection{7.2 Comparing two controls without fitting a relaxation time}

Use \(v_0=(1,0)^{\mathsf T}\) for fixed tilt and
\(w=(1,-\alpha_{\rm occ})^{\mathsf T}\) for compensation.
The same matrix governs both powers. To bound the ratio
\(R_0=w^{\mathsf T}Zw/(v_0^{\mathsf T}Zv_0)\), write \(H=U_*-L\),
\(a=w^{\mathsf T}Lw\), \(b=v_0^{\mathsf T}Lv_0>0\), and
\((d,e,g)=(w^{\mathsf T}Hw,v_0^{\mathsf T}Hv_0,w^{\mathsf T}Hv_0)\).
The two roots \(z_-\le z_+\) of
\[
 (a-zb)\,[a+d-z(b+e)]-z(de-g^2)=0
 \tag{16}
\]
give the limiting range of savings \([1-z_+,1-z_-]\).
Indeed \(Z=L+H^{1/2}QH^{1/2}\) for \(0\preceq Q\preceq I\).
For \(z\ge0\), the minimum and maximum of
\(w^{\mathsf T}Zw-zv_0^{\mathsf T}Zv_0\) equal \(a-zb\)
plus the negative and positive eigenvalue, respectively, of
\(H^{1/2}(ww^{\mathsf T}-zv_0v_0^{\mathsf T})H^{1/2}\),
using zero for an absent sign. Their product is the left side
of (16). Each extremum decreases strictly with \(z\), so its zero
is the corresponding endpoint.

Equation (15) also applies after averaging \(K_1,K_2,Z_\omega\)
with common nonnegative weights over frequencies, by mixing the
moment measures before taking the Schur complement. This gives a
valid enclosure. Shared dynamics across frequencies may impose
further constraints.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{Fig3.pdf}
\caption{Deciding whether compensation saves at least two percent
at 2 mHz, the upper edge of the proposed band. Circles use
\(K_2\) alone in place of the full response. Bars use both finite
integrals. Diamonds give the full model solution. The dashed line
marks an illustrative target. The bars give the resulting range of savings for exact equilibrium
force covariance integrals, without sampling error.}
\label{fig:oneperiod}
\end{figure}

At 2 mHz a full period is 500 s. For the two slower models in
Sec.~6.3, cutting the integral at 500 s gives savings of \(1.41\%\)
for the coupled model and \(1.94\%\) for uniform slowing. With the
additional integral to 250 s, the limits are \(1.748\)--\(1.946\%\)
and \(2.432\)--\(2.718\%\), rounded outwards. Thus only uniform
slowing clears the illustrative \(2\%\) target (Fig.~\ref{fig:oneperiod}).
The full responses give \(1.749\%\) and \(2.432\%\).

\begin{center}
\begin{minipage}{.96\linewidth}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Dynamics & One-period cutoff & Two-integral bounds & Full response\\
\midrule
One coordinate & 19.02 & 19.03--19.30 & 19.05\\
Uniform slowing & 6.73 & 7.01--7.55 & 7.08\\
Slow coordinate & 4.74 & 4.94--5.33 & 4.99\\
\bottomrule
\end{tabular*}
\par\smallskip\raggedright
\textbf{Table 4.} Percent of fixed-tilt friction saved for the
trapezoidal average over nine equally spaced frequencies in the band of Sec.~6.3
(\(0.5\)--\(2.0\) mHz, \(B=5.5\), \(P_R=0.65\)).
Limits are rounded outwards. Each frequency has its own period,
so the maximum lag is 2000 s. Ratios use averaged matrices.
\end{minipage}
\end{center}

The upper limit for the slow coordinate is below the lower limit
for uniform slowing (Table 4). The result separates this model
from the particular rate multiplier fitted to the occupancy correlation time.
We computed the two integrals on the finer grid by projecting
the generator onto the force vectors and their resolvents at 10
or 16 positive real shifts, then integrating the reduced exponential
modes to the two cutoffs. For comparison we used the full complex
resolvent with the lowest 13 nonstationary modes for the signed
tails, adding the first exponential correction to obtain \(K_1\)
and subtracting the second to obtain \(K_2\). Across the nine frequencies and the band,
the two routes agreed on the saving endpoints to within \(10^{-9}\)
in absolute fraction. The fine and coarse grids used for the optical comparison
gave band endpoints within \(0.002\) percentage points of each other.

\subsection{7.3 Precision and sampling of the force records}

How accurate must the two integrals be to distinguish slow
relaxation from uniform slowing? Let \(\widehat K_j\) be nominal
positive definite matrices. Suppose that, simultaneously in both
models and for both integrals,
\((1-\epsilon)\widehat K_j\preceq K_j\preceq
(1+\epsilon)\widehat K_j\).
This relative error is required for every quadratic form, with
the slope and the rate multiplier fixed. Put
\(T_0=(2\widehat K_1-\widehat K_2)^{-1}\widehat K_1\)
and \(X=I-T_0\), assuming the inverse is positive definite.
A conservative replacement for (15) is
\[
 \widehat L-\epsilon\left[X^{\mathsf T}\widehat K_1X+
 T_0^{\mathsf T}(\widehat K_1+\widehat K_2)T_0\right]
 \preceq Z_\omega\preceq (1+\epsilon)\widehat U_* .
 \tag{17}
\]
Here hats indicate (15) evaluated at the nominal matrices.
For any \(T_0\) the block inequality in Sec.~7.1 bounds \(Z_\omega\)
below by \(X^{\mathsf T}K_1 T_0+T_0^{\mathsf T}K_1 X+
T_0^{\mathsf T}K_2T_0\). At the nominal values the chosen \(T_0\)
gives \(\widehat L\). Bounding the error in the cross term by the
sum of the two diagonal forms gives (17).

For the model band matrices, (16) with (17) still separates uniform
slowing from the slow coordinate at \(\epsilon=0.005\), by at
least \(0.27\) percentage points. At \(\epsilon=0.01\) these
conservative intervals overlap. Even at \(\epsilon=0.02\) the
slow-coordinate saving is below half the one-coordinate saving.
These are sensitivity calculations. Establishing the error premise
from repeated records requires simultaneous uncertainty estimates,
including drift and control calibration. The acquisition estimates
in Sec.~6.3.2 concern a different estimator.

The single-frequency choice has a different precision requirement.
At 2 mHz the illustrative threshold decision in Fig.~\ref{fig:oneperiod}
holds at \(\epsilon=0.0002\), but the slow-coordinate interval
reaches across the target at \(\epsilon=0.0005\). If the goal
is to distinguish the two models, the lower end of the band is
more informative at equal relative precision. At \(\epsilon=0.01\)
only 0.5 and 0.6875 mHz of the nine tested frequencies still
give disjoint intervals for the slow coordinate and uniform
slowing. At \(\epsilon=0.02\) only 0.5 mHz does. This advantage
requires lags up to 2000 s at 0.5 mHz, compared with 500 s at
2 mHz. It applies when drift permits comparable relative precision
at those longer lags.

A time grid also requires an aliasing correction. For spacing
\(\Delta=\pi/(m\omega)\) with positive integer \(m\), use trapezoidal
sums for both \(K_j\). Summing each geometric series replaces
\(\lambda/(\lambda^2+\omega^2)\) in the moment argument by
\[
 F_\Delta=\frac{\Delta(1-q^2)}
 {2[1-2q\cos(\omega\Delta)+q^2]},\qquad q=e^{-\lambda\Delta}.
\]
The two factors \(1+r\) and \(1-r^2\) are unchanged. The Fourier
series of the periodic sum of the Lorentzian gives
\(F_\Delta=\sum_{k\in\mathbb Z}
\lambda/[\lambda^2+(\omega+2\pi k/\Delta)^2]\).
Bounding the two terms at \(\pm k\), \(k\ge1\), by their values
at \((2k-1)\pi/\Delta\) bounds the extra sum by
\((\Delta/2)\tanh(\lambda\Delta/2)\le\Delta(1-q)/2\).
Thus subtract \(\Delta[C(0)-C(\Delta)]/2\) from the lower
matrix obtained from sampled moments, retaining the upper matrix.
After either error correction, use (16) directly only with a
positive semidefinite lower matrix and a strictly positive lower
reference cost. Otherwise bound the contrast for a fixed
nonnegative target ratio as in Sec.~7.2, checking separately
that the reference cost is positive. Measurement
noise, finite camera exposure and missing samples require their own
calibration.

\subsection{7.4 What position data alone establish}

We checked the five position arrays used to reconstruct the double
well in the work of Muruga et al.~[19], from their first public dataset [20]. Following
\texttt{Figure\_4bd.m}, we used a fixed origin of 133 pixels and
16 nm per pixel. The five files in \texttt{Raw\_Data\_4\_bd/Potential}
contain \(2\,946\,026\) positions, of which \(1\,680\,007\) are
to the right of that origin. The pooled fraction is \(0.5703\).
Individual file fractions range from \(0.4994\) to \(0.6705\).
These are correlated observations. A range across files does not
by itself establish drift. The files provide a check on the position
readout. Estimating the work contrast in Table 4 also requires
a matched second liquid and calibrations of the two energy
derivatives. We exclude runs selected by an extraction trigger.

\section{8. Which measurement distinguishes the two dynamics?}
\label{absolute}

\subsection{8.1 Absolute work after occupancy compensation}

Consider the second decision: can an effective one-coordinate
Markov model, whose clock is fitted to the measured occupancy
correlation time, predict low-frequency barrier work in a second
liquid? Short-time diffusion can constrain a global rescaling of
time, but does not give its error in predicting this work. At 2 mHz the
two slower models differ in saving by only 0.68 percentage points.
In contrast, their predictions for the work needed to carry out
the \emph{same compensated modulation} differ by a third.

Write \(C\) and \(U\) as subscripts for the coupled and uniformly
slowed models. The latter uses \(r=0.37195\) in Eq.~(13). In both,
the measured force combination is \(F=u-\alpha_{\rm occ}v\), with
\(\alpha_{\rm occ}=-0.0036401\). For the operating point of Table~4,
the friction \(w^{\mathsf T}Z_\omega w\) in seconds is 0.010503
in \(C\) and 0.007876 in \(U\) at 2 mHz. Equation (11) gives a work
ratio of 1.3335 at equal amplitude and temperature in linear response. Dividing
each work by its own fixed-tilt cost largely removes this difference,
since the fixed-tilt cost ratio is itself 1.3242.

The choice of force matters. Across the nine tested frequencies
the ratio for tilt alone, \(Z_{C,vv}/Z_{U,vv}\), lies between
0.9982 and 1.0018. The compensated ratio ranges from 1.3334
to 1.3366. At every point it is within 0.00067 of the largest
possible cost ratio for any common direction, the largest
eigenvalue of \(Z_U^{-1/2} Z_C Z_U^{-1/2}\). Indeed the cost ratio
is the Rayleigh quotient of this matrix at \(Z_U^{1/2}w\).
This comparison uses
the equilibrium calibration alone to choose the direction.
The force \(v=x\) largely tracks which well is occupied. Compensating
the change in occupancy removes the difference of conditional
means from \(F\), leaving sensitivity to motion within the wells and
to correlations with the hidden coordinate. In this model, matching one interwell time
predicts the response to tilt much better than the cost of changing
the barrier.

\subsection{8.2 A measurement from repeated equilibrium records}

Here one period is the duration of each equilibrium record,
whereas in Sec.~7 it was the longest covariance lag.
At frequency \(f=\omega/(2\pi)\), divide each record of length
\(T=1/f\) into 32 equal intervals. Average the calibrated
instantaneous \(F\) over each interval to obtain \(\bar F_j\).
With the fixed zero-sum weights in the Appendix, compute
\[
 Y=\sum_{j=1}^{32} b_j\bar F_j,\qquad
 D_T=\frac{T}{64}Y^2,\qquad P=\mathbb E D_T .
 \tag{18}
\]
The zero sum removes any constant force offset on that record.
For the uniformly slowed reference, take a Newtonian record of
length \(rT\) and form its 32 averages, retaining the same
prefactor \(T/64\). At 2 mHz these records last 186 and 500 s
in the Newtonian and test liquids, respectively. Average the
\emph{force} after applying the calibration to each resolved
position. In general, applying a nonlinear force law to the
mean position gives a different quantity.

Dechant [12] bounds equilibrium spectra from the zero-frequency
value and the high-frequency coefficient. Riedel and Sidorenko
[13] minimize the leading local spectral bias of a taper.
Sza\'nkowski and Cywi\'nski [14] calculate finite-duration
corrections for Lorentzian noise. Here the input is one
mean squared projection per liquid and the error criterion
covers all positive relaxation rates. \begin{proposition}[One-period projection bias]\label{prop:one-period-bias} Under the assumptions
of Sec.~7.1, for the continuous force averages in Eq.~(18), the bounds are (with \(P_U>0\) for the ratio)
\[
 m\zeta_{\rm occ}(\omega)\le P\le\zeta_{\rm occ}(\omega),
 \qquad m=0.85148,\qquad
 m\,\frac{P_C}{P_U}\le
 \frac{\zeta_{C,{\rm occ}}}{\zeta_{U,{\rm occ}}}
 \le\frac{P_C}{mP_U}.
 \tag{19}
\]
With a fixed multiplicative correction, the worst relative bias in expectation of the 32-bin estimate is below \(8.03\%\). Any fixed nonnegative sum of squared projections with zero-integral weights over one period, with real square-integrable weights,
has worst relative bias in expectation of at least \(7.8759\%\). The Appendix proves this lower bound and the minimax upper bound of \(8.0217\%\) supplied by the 32-bin estimate. \end{proposition}

Resolving the force within the bins requires
adequate bandwidth. For instantaneous point samples the variance
of a weighted sum stays positive as a unit-variance mode becomes
arbitrarily fast, while its friction tends to zero. Such samples
require an independent check of the unresolved spectral weight.

At 2 mHz the predicted \(P_C/P_U=1.3250\) gives a lower
work ratio of 1.1282. A single cosine projection yields a
similar ratio, 1.3212. Occupancy compensation is a control choice for reducing loss;
for diagnosing a failure of the occupancy-fitted reference, either
absolute barrier reading can retain the contrast. The main gain in
contrast comes from the physical quantity compared. The 32 averages give an explicit
bound on its interpretation. If both input means are within a
fraction \(\epsilon\) of their nominal values and the true
rate multiplier is between \((1-\delta)r\) and \((1+\delta)r\),
a conservative lower work ratio is
\[
 m\,\frac{\widehat P_C}{\widehat P_U}
 \frac{1-\epsilon}{1+\epsilon}(1-\delta).
 \tag{20}
\]
Here \(\widehat P_U\) uses the nominal clock. Multiplying a rate
by \(k>0\) changes its Lorentzian friction by a factor between
\(\min(k,1/k)\) and \(\max(k,1/k)\), which proves the clock
correction. For the model means, \(5\%\) errors on both
inputs with an exact clock leave a lower ratio of 1.0207
(rounded down). Allowing a further \(5\%\) clock error lowers
it to 0.9697. With that clock error and \(3\%\) input errors
the lower ratio is still above 1.009. These are joint tolerances
at fixed force calibration. In a separate model check, varying
each slope independently by up to \(10\%\) of its magnitude
leaves the projected ratio above 1.324 at 2 mHz. The perturbed
directions need no longer preserve occupancy exactly.

\subsection{8.3 Testing uniform slowing with finite records}

We test the prediction of the fitted clock at the scale of the
chosen force measurement. Under a pure change of clock, the
projected force pairs measured as in Sec.~8.2 have the same
joint distribution. The null requires equality in law of the joint
projections of \(u,v\) in the test liquid over \(T\) and the Newtonian
reference over \(rT\), with matched acquisition and calibration.
The test addresses this restricted prediction rather than a
rescaling of all microscopic time scales. Matching just
the covariances in Eq.~(13) would not justify swapping labels. The exchange test needs no Gaussian assumption. With independent equilibrium records, pair the
two samples in acquisition order and randomly swap the two
liquid labels within each pair. Keep both forces together.
For compensated work use the difference of sample means of
\(D_T\), test liquid minus reference. Compare this statistic with
the values after 999 independent sets of swaps. Count the original
value as well and reject when at most 50 of the 1000 values
are at least as large. Exchangeability under the null gives a
one-sided test at level \(0.05\) for a specified clock and matched
calibrations. An estimated clock needs independent calibration
and uncertainty propagation, for example by testing all plausible
clocks with an allowance for the calibration error probability.

\begin{figure}[htbp]
\centering
\includegraphics[width=.99\linewidth]{Fig4.pdf}
\caption{What a rescaling of time misses. (a) Full linear-response
work ratios in the model at the nine frequencies of Table~4.
(b) Rejection fractions on the same simulated force records for
four separate tests. Points show the smaller time step, with
individual exact binomial 95\% intervals over simulation groups.
The vertical dotted line marks 5\%. The larger groups combine
adjacent smaller ones.}
\label{fig:contrast}
\end{figure}

We simulated the two models at 2 mHz using the Metropolis-adjusted
Langevin algorithm with Eq.~(8) for the coupled bath and the time-rescaled one-coordinate model for the reference. We started each
path independently from the equilibrium position density on a
\(10^{-4}\) grid in \([-3,3]\), drawing the hidden coordinate
from its conditional Gaussian law in the coupled model.
A Gaussian proposal with mean increment \(-M\nabla V_{\rm model}\,\Delta t\) and
covariance \(2M\Delta t\) used the mobility \(M\) and potential \(V_{\rm model}\)
of the corresponding dynamics, \(M=\mathrm{diag}(1,\nu)\)
for the coupled model and \(M=r\) for the scalar reference (a simulated duration \(T\), equivalent to unit mobility over \(rT\) in Sec.~8.2), with the proposal density ratio
included in acceptance. We used 3200 and 6400 steps per bin,
with simulated times converted by the 4.70 s time unit.
For each step size and model, an initial 8192 paths and a further
24576 paths gave 128 disjoint groups of 256 pairs. The seed
ranges were disjoint across both models and both step sizes.
The pooled projected ratios were 1.346 and 1.341, with estimated
Monte Carlo standard errors 0.0171 and 0.0174, respectively,
from first-order propagation of the independent sample means.
Both are compatible with the finite-volume value 1.325 at this
sampling precision; the sampling errors do not bound time
discretization error.

On the same paths, we repeated the test with fixed tilt
(\(F=u\)), tilt alone (\(F=v\)) and the ratio-based saving statistic
\(1-\overline D_{\rm occ}/\overline D_{\rm fixed}\), where each bar
denotes an average over the records in the group.
For the saving we tested for a decrease and recomputed each
ratio after every swap. For all three absolute readings we
tested for an increase. These are separate comparisons of
sensitivity. In an experiment select the statistic in advance.

\begin{center}
\begin{minipage}{.98\linewidth}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Pairs & Groups & Compensated & Fixed tilt & Saving & Tilt alone\\
\midrule
256 & 128 & 86 / 80 & 78 / 79 & 7 / 9 & 5 / 7\\
512 & 64  & 61 / 53 & 60 / 54 & 4 / 6 & 5 / 7\\
\bottomrule
\end{tabular*}
\par\smallskip\raggedright
\textbf{Table 5.} Groups rejecting uniform slowing at the larger
and smaller time steps, in that order. Each pair contains one
record per model. The second row is an exploratory regrouping.
\end{minipage}
\end{center}

With 256 pairs at the finer step, 75 groups rejected only
with compensated cost and four only with the saving when comparing
these two tests. For independent groups from the same model,
the compensated test rejected in 5 and 3 of 64 comparisons
for uniform slowing and 4 of 64 at each step for the coupled
model. Figure~\ref{fig:contrast} shows the similar performance
of both absolute barrier readings. Rejection alone cannot
identify the bath mechanism. To order steady work at a specified
confidence level, use (19) with simultaneous bounds on the means.

At 512 pairs the records alone take 71.11 h in the test liquid
and 26.45 h in the Newtonian reference, before independent
preparation, calibration or checks for drift. As a check on
the variability of real readouts, we divided each position
file of Sec.~7.4 into nonoverlapping blocks of 1024 frames,
discarding the final remainder in each file. Applying the
32 weights to means of 32 positions gave 2874 blocks.
For the squared position projection, the ratio of sample
standard deviation to mean ranged from 1.75 to 2.17 across
files, compared with \(\sqrt{2}\) for the square of a centered
Gaussian projection. This motivates checking the empirical
variability and effective number of independent force records
before using the acquisition budget in Table~5. The position
channel alone does not determine the force variability or
the required number of records.

\section{9. Conclusion}\label{conclusion}

In the optical-trap model, matching the equilibrium position distribution and occupancy correlation time leaves a measurable difference in predicted work. At 2 mHz, under the same compensated modulation, the coupled slow coordinate raises the excess work per cycle by 33\% over matched uniform slowing. The two savings fractions, each measured relative to its own fixed-tilt cost, differ by only 0.68 percentage points. In finite-record simulations, either absolute barrier-work statistic rejected the specified time rescaling more often than the savings ratio.

Conditional equilibrium measurements give the slope that cancels the first-order change in equilibrium well occupancy along the control path. At fixed nonzero harmonic coupling, even the least-dissipative tilt leaves a positive friction term proportional to the inverse hidden mobility as that mobility tends to zero, when frequency is taken to zero first.

For reversible overdamped dynamics, half-period and full-period covariance integrals bound friction at the driving frequency within a factor of \(9/8\) in a fixed direction with positive friction. An upper bound at zero frequency requires independent information about slow modes. In the band-averaged sensitivity test, even a \(2\%\) relative uncertainty bound on the input matrices places the coupled model's saving below half the one-coordinate prediction.

The rescaled 32-bin estimate bounds the systematic bias of a one-period reading formed from continuous force averages. Public position records provide an external check of the position readout for the proposed optical-trap test. The experiment can test the occupancy-based clock by comparing absolute work under matched driving, and measure the saving by applying both calibrated control directions.

\section{Appendix. How closely can one cycle measure friction?}
\label{window-proof}

We give the weights for the experiment and prove a limit on the
accuracy of this type of measurement. The error here is the difference
between an expectation and the infinite-time response. It persists
when the number of records tends to infinity.

\textbf{The 32 weights.}
Read the following integers by rows and divide the vector by its
Euclidean norm to obtain \(b\) in Eq.~(18).
{\small
\[
\begin{array}{rrrrrrrr}
18017&20295&21394&21234&19808&17178&13474&8888\\
3660&-1932&-7589&-13009&-17900&-22000&-25089&-27002\\
-27640&-26973&-25042&-21957&-17893&-13076&-7773&-2278\\
3106&8084&12385&15776&18077&19170&19004&17603
\end{array}
\]}
Their sum is zero. We chose them numerically by raising the minimum
single-rate response with the two endpoint responses constrained to
one, then rounded to integers while retaining zero sum. The following
bounds use the printed integers.

\textbf{A bound for every relaxation rate.}
Use phase \(x=\omega t\), \(0\le x\le2\pi\), and let \(F\)
denote a scalar force. For a real square-integrable weight \(h\)
of zero integral, extended by zero, form
\((\int h(x)F(x/\omega)\,dx)^2/(2\omega)\).
Here \(h\) denotes the weight, distinct from the tilt in the potential.
A covariance \(e^{-\lambda |t|}\) has friction
\(\ell/[\omega(1+\ell^2)]\) with \(\ell=\lambda/\omega\).
The ratio of the expected reading to this friction is
\[
 R_h(z)=\frac{1+\ell^2}{2\ell}
 \iint h(x)h(y)e^{-\ell|x-y|}\,dx\,dy
 =\int_{\mathbb R}\frac{|\widehat h(\nu)|^2}{1+z(\nu^2-1)}
 \frac{d\nu}{2\pi},\qquad z=\frac{1}{1+\ell^2}.
 \tag{21}
\]
Here \(\widehat h(\nu)=\int e^{-i\nu x}h(x)\,dx\). The phase \(x\)
and Fourier variable \(\nu\) are local to the Appendix, not the
particle position and hidden mobility.
The Fourier representation shows convexity in \(z\).
The endpoints are \(A=\int h^2\) and
\(B=\int H^2\), where \(H(x)=\int_{-\infty}^x h(y)\,dy\). Here \(A,B,H\) are local appendix notation, distinct from the barrier and earlier response quantities.
Indeed \(H\) has compact support, and the endpoint integrands
together dominate all intermediate ones.

Put \(d=2\pi/32\), \(h=b_j/\sqrt d\) in bin \(j\).
Then \(A=1\) and \(B=d^2\sum_j[(\sum_{i<j}b_i+b_j/2)^2+b_j^2/12]\)
lies between 0.99999970 and 0.99999972. Integrating over each pair
of bins, with \(u=\ell d\), \(q=e^{-u}\), gives
\[
 R_h=(1+\ell^{-2})
 \left[1-\frac{1-q}{u}+
 \frac{(1-q)^2}{u}\sum_{k=1}^{31}q^{k-1}
 \sum_{j=1}^{32-k}b_j b_{j+k}\right].
\]
At \(\ell=0.91579153\) the tangent in \(z\) takes values between
0.85148766 and 0.85148768 at both endpoints. Thus
\(m=0.85148\le R_h\le1\) everywhere. Integrating against the
nonnegative friction measure of Sec.~7.1 proves Eq.~(19).
The tangent and the finite sums below can be checked with
40-digit interval arithmetic in \path{certificate.py}.

\textbf{A limit for positive quadratic estimates.}
Consider any fixed finite sum of such squared projections with
nonnegative coefficients absorbed into the weights. This includes
positive semidefinite quadratic forms of finitely many force
integrals that remove a constant offset. Allow an overall
rescaling. The smallest possible worst relative bias over all
positive relaxation rates in this class lies between
\(7.8759\%\) and \(8.0217\%\). The upper bound follows on
multiplying (18) by \(2/(1+m)\).
For comparison, an equal average of the squared projections with
\(h=\cos x/\sqrt{\pi}\) and \(h=\sin x/\sqrt{\pi}\)
has endpoint responses 1 and 2. Even with rescaling its worst bias
is at least \(1/3\). Cosine alone is more accurate, with
\(R=1-\ell(1-e^{-2\pi\ell})/[\pi(1+\ell^2)]\).

For the lower bound fix \(\ell=0.9105104\), \(a=0.684662\),
\(b_*=0.1693195\). We show \(R_h\le aA+b_* B\) there.
Expand \(h=\sum_{j\ge1}c_j\cos(k_jx)/\sqrt{\pi}\),
\(k_j=j/2\), so \(A=\sum c_j^2\), \(B=\sum c_j^2/k_j^2\).
Integrating the exponential kernel against each cosine gives
\[
 aA+b_*B-R_h
 =\sum_{s=\pm1}\left[
 \sum_{(-1)^j=s}D_j c_j^2+
 \rho_s\left(\sum_{(-1)^j=s} u_j c_j\right)^2\right],
\]
\[
 u_j=(\ell^2+k_j^2)^{-1},\qquad
 D_j=a+b_*/k_j^2-(1+\ell^2)u_j,\qquad
 \rho_s=\ell(1+\ell^2)(1-s e^{-2\pi\ell})/\pi .
\]
In each parity only the first diagonal entry is negative.
Eliminating the other coordinates by a Schur complement therefore
shows that nonnegativity of this block is equivalent to
\(1+\rho_s\sum_{(-1)^j=s}u_j^2/D_j\le0\).
The sums including the leading 1 through \(j=500\) are below
\(-2.71\,10^{-7}\) and \(-5.00\,10^{-7}\) for even and odd
indices, respectively. Using \(\sum_{j>500}j^{-4}\le1/(3\cdot500^3)\)
bounds the entire remainder of each parity sum by
\[
 \frac{16\rho_s}{3\cdot500^3[a-4(1+\ell^2)/500^2]}
 <3.32\,10^{-8}.
\]
This proves the inequality for finite expansions, hence by continuity
for all such weights. If a sum has worst bias \(\eta\), both sums of
endpoint responses are at most \(1+\eta\), whereas the sum at the
specified rate is at least \(1-\eta\). Consequently
\(\eta\ge(1-a-b_*)/(1+a+b_*)\). This restriction concerns fixed
nonnegative quadratic estimates. The two signed covariance
integrals and nonlinear bounds of Sec.~7 use different information.

\section{Reproducibility}\label{reproducibility}

Online Resource 1 describes the numerical cross-checks and acquisition assumptions and maps the scripts and outputs for Secs.~2--8 and the Appendix. Online Resource 2 contains the machine-readable reproduction files, including six scripts from the earlier manuscript \emph{Low-dissipation control of a Brownian barrier at fixed well occupancy}, the additional fifteen scripts, the simulation projection arrays, the output tables and instructions for replaying or regenerating them.

The accompanying finite-lag calculations use
\path{cycle_bound.py}, \path{finite_lag_check.py},
\path{uncertainty.py}, \path{frequency_choice.py} and \path{edge_plot.py} for Eqs.~(14)--(17),
Table~4 and Fig.~3. The script \path{track_check.py} takes the
directory containing the five position files as its argument.

The one-period projection and optical comparison are implemented
in \path{measurement.py}, \path{certificate.py} and
\path{clock_test.py}. The independent paths, randomisation tests,
budget comparison and figure use \path{path_check.py},
\path{extra_trials.py}, \path{experiments.py}, \path{budget.py}
and \path{contrast_figure.py}. The script \path{design_check.py}
reconstructs the weights, independently evaluates the response
by propagating the exponential kernel from bin to bin, and
computes the pooled-ratio sampling errors from the saved projections.

\subsection{AI use disclosure and computational checks}\label{ai-use-disclosure-and-computational-checks}

OpenAI Codex and ChatGPT assisted with literature searches, manuscript drafting and language editing, code development, data processing, and symbolic and numerical checks; Google Gemini assisted with exploratory analysis, language editing, and symbolic and numerical checks. The author takes responsibility for the manuscript and its scientific interpretation.

The one-coordinate friction calculation was checked against a finite-volume solution and a harmonic model with known friction. For the slow-coordinate limit, a separate one-dimensional marginal calculation tests the two-coordinate result. The archived scripts identify the grids, mobilities and operating points used in these comparisons.

\section{Data Availability}\label{data-availability}

Online Resource 2 contains the code and calculated outputs for this work, including the earlier six-script reproduction archive and the additional finite-lag and one-period calculations. The files needed for the model calculations and replay of the saved projection arrays are included in Online Resource 2. The figures were generated with Matplotlib. The optical-tweezer experiment is proposed in Sec.~6. The position data used in Secs.~7.4 and 8.3 are from version~1 of the public archive [20]; the five source files are identified by path and checksum in Online Resource 2 and can be obtained from that archive.

\textbf{Online Resource 1.} Supplementary methods, numerical checks, acquisition estimates and the script-to-output map (PDF).

\textbf{Online Resource 2.} Code, outputs, simulation arrays and instructions: \texttt{ESM\_2.zip}, Zenodo \href{https://doi.org/10.5281/zenodo.25228409}{10.5281/zenodo.25228409}.

\section{Statements and Declarations}\label{statements-and-declarations}

\textbf{Funding.} This work received no external funding.

\textbf{Competing interests.} The author declares no competing interests.

\textbf{Author contributions.} Rongzhen Dai set the research direction, reviewed the manuscript, and takes responsibility for its content.

\section{References}\label{references}
\small

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  M. Gavrilov and J. Bechhoefer, ``Arbitrarily slow, non-quasistatic, isothermal transformations,'' \emph{Europhys. Lett.} \textbf{114}, 50002 (2016). \url{https://doi.org/10.1209/0295-5075/114/50002}.
\item
  M. Gavrilov, R. Chétrite, and J. Bechhoefer, ``Direct measurement of weakly nonequilibrium system entropy is consistent with Gibbs--Shannon form,'' \emph{Proc. Natl. Acad. Sci. U.S.A.} \textbf{114}, 11097--11102 (2017). \url{https://doi.org/10.1073/pnas.1708689114}.
\item
  A. Zhong and M. R. DeWeese, ``Beyond linear response: Equivalence between thermodynamic geometry and optimal transport,'' \emph{Phys. Rev.~Lett.} \textbf{133}, 057102 (2024). \url{https://doi.org/10.1103/PhysRevLett.133.057102}.
\item
  S. Blaber and D. A. Sivak, ``Efficient two-dimensional control of barrier crossing,'' \emph{Europhys. Lett.} \textbf{139}, 17001 (2022). \url{https://doi.org/10.1209/0295-5075/ac765d}.
\item
  D. A. Sivak and G. E. Crooks, ``Thermodynamic metrics and optimal paths,'' \emph{Phys. Rev.~Lett.} \textbf{108}, 190602 (2012). \url{https://doi.org/10.1103/PhysRevLett.108.190602}.
\item
  J. R. Sawchuk and D. A. Sivak, ``Global thermodynamic manifold for conservative control of stochastic systems,'' \emph{Phys. Rev.~Research} \textbf{8}, 013004 (2026). \url{https://doi.org/10.1103/j59j-q88v}.
\item
  A. N. Drozdov and P. Talkner, ``Thermally activated escape processes in a double well coupled to a slow harmonic mode,'' \emph{J. Chem. Phys.} \textbf{105}, 4117--4128 (1996). \url{https://doi.org/10.1063/1.472282}.
\item
  F. Ginot, J. Caspers, M. Krüger, and C. Bechinger, ``Barrier crossing in a viscoelastic bath,'' \emph{Phys. Rev.~Lett.} \textbf{128}, 028001 (2022). \url{https://doi.org/10.1103/PhysRevLett.128.028001}.
\item
  L. Lavacchi, B. A. Dalton, and R. R. Netz, ``Non-Markovian equilibrium and non-equilibrium barrier-crossing kinetics in asymmetric double-well potentials,'' \emph{Eur. Phys. J. E} \textbf{48}, 26 (2025). \url{https://doi.org/10.1140/epje/s10189-025-00488-1}.
\item
  F. R. Schwarzl, ``Numerical calculation of storage and loss modulus from
  stress relaxation data for linear viscoelastic materials,''
  \emph{Rheol. Acta} \textbf{10}, 165--173 (1971).
  \url{https://doi.org/10.1007/BF02040437}.
\item
  B. Fritzsche, B. Kirstein, and C. M\"adler, ``On the structure of Hausdorff moment sequences of complex matrices,'' in \emph{Advances in Complex Analysis and Operator Theory}, eds. F. Colombo, I. Sabadini, D. C. Struppa, and M. B. Vajiac (Birkh\"auser, Cham, 2017), pp. 165--217. \url{https://doi.org/10.1007/978-3-319-62362-7_7}. Author manuscript: \href{https://arxiv.org/abs/1701.04246v2}{arXiv:1701.04246v2}.
\item
  A. Dechant, ``Thermodynamic constraints on the power spectral density in and out of equilibrium,'' arXiv preprint arXiv:2306.00417v1 (2023). \url{https://doi.org/10.48550/arXiv.2306.00417}.
\item
  K. S. Riedel and A. Sidorenko, ``Minimum bias multiple taper spectral estimation,'' \emph{IEEE Trans. Signal Process.}
  \textbf{43}, 188--195 (1995).
  \url{https://doi.org/10.1109/78.365298}.
\item
  P. Sza\'nkowski and {\L}. Cywi\'nski, ``Accuracy of dynamical-decoupling-based spectroscopy of Gaussian noise,'' \emph{Phys. Rev. A}
  \textbf{97}, 032101 (2018).
  \url{https://doi.org/10.1103/PhysRevA.97.032101}.

\item
  J. R. Sawchuk and D. A. Sivak, ``Thermodynamic geometry of friction on graphs: Resistance, commute times, and optimal transport,'' \emph{Phys. Rev.~E} \textbf{114}, L022105 (2026). \url{https://doi.org/10.1103/bhr1-lplt}.
\item
  F. Legoll and T. Lelièvre, ``Effective dynamics using conditional expectations,'' \emph{Nonlinearity} \textbf{23}, 2131--2163 (2010). \url{https://doi.org/10.1088/0951-7715/23/9/006}.
\item
  A. M. Berezhkovskii, A. Szabo, N. Greives, and H.-X. Zhou, ``Multidimensional reaction rate theory with anisotropic diffusion,'' \emph{J. Chem. Phys.} \textbf{141}, 204106 (2014). \url{https://doi.org/10.1063/1.4902243}.
\item
  L.-J. Huang, Y.-H. Mao, and T. Wang, ``Variational principles for asymptotic variance of general Markov processes,'' \emph{Acta Math. Sin., Engl. Ser.} \textbf{39}, 107--118 (2023). \url{https://doi.org/10.1007/s10114-022-1226-z}.
\item
  L. Muruga, F. Ginot, S. A. M. Loos, and C. Bechinger, ``The extraction of work from hidden degrees of freedom,'' \emph{Nat. Phys.} (2026). \url{https://doi.org/10.1038/s41567-026-03442-w}. Earlier preprint: \href{https://arxiv.org/abs/2603.06160v1}{arXiv:2603.06160v1}.
\item
  L. Chinnakanna Muruga, ``Extracting work from hidden degrees of freedom,'' Zenodo, dataset, version 1 (2026).
  \url{https://doi.org/10.5281/zenodo.18715334}.

\end{enumerate}

\clearpage
\begingroup

\begin{center}{\Large\bfseries Supplemental Material for Low-dissipation barrier control with equilibrium occupancy compensation\par}\vskip1em Rongzhen Dai\end{center}

\begin{center}
Online Resource 1\\
Independent Researcher, Yangzhou, China\\
\href{mailto:dairongzhen3@gmail.com}{dairongzhen3@gmail.com}
\end{center}

\section{S1. Numerical checks and archive}\label{sup:s1.-numerical-checks-and-archive}

Online Resource 2 (\texttt{ESM\_2.zip}, \url{https://doi.org/10.5281/zenodo.25228409}) contains the reproduction materials for the entire article. The six earlier scripts for Secs.~2--6 are preserved in the legacy directory with their numerical outputs; the additional fifteen scripts for Secs.~7--8 and the Appendix are mapped in Sec.~S3. All run commands and file locations are given in the README of Online Resource 2.

Each file stem below identifies both the Python program in \texttt{legacy/scripts/} (extension .py) and its archived numerical output in \texttt{legacy/outputs/} (extension .txt).

\begin{center}\small
\begin{tabular}{@{}p{.50\linewidth}p{.44\linewidth}@{}}\hline
Calculation & File stem \\\hline
Flux, tilt tolerance, sample estimates and Fig. 1 & \texttt{barrier\_calibration} \\
One-coordinate controls and finite-frequency response & \texttt{one\_coordinate\_response} \\
Coupled model, marginal Poisson check and friction & \texttt{hidden\_coordinate\_response} \\
Retained-saving thresholds & \texttt{retained\_saving} \\
Optical-trap model and direct two-liquid contrast & \texttt{optical\_response} \\
Uniform slowing and acquisition estimates & \texttt{acquisition\_estimates} \\
\hline\end{tabular}
\end{center}

For the one-coordinate problem, the flux quadrature is checked against a reversible finite-volume calculation. The harmonic benchmark uses \(U=x^2/2\) and the fourth-power observable, with equilibrium variance \(96\) and friction \(42\) in the units of the main text. For the coupled model, a harmonic calculation and the decoupled quartic model check the numerical procedure. At \(B=12\), \(h=0.05\), \(c=\kappa=1\), and \(\nu=0.01\), the compensated-to-fixed friction ratio is \(0.85824725\) and \(0.85824929\) on the two grids. The retained-saving scan places the half-retention crossing near \(\nu=0.0351\) at that operating point. The saved outputs contain the grid specifications and the remaining mobility comparisons.

\newpage

\section{S2. Spectral estimates and record length}\label{sup:s2.-spectral-estimates-and-record-length}

Each sampled equilibrium trajectory supplies the two calibrated energy derivatives. Their spectral matrix is formed from the two autospectra and the symmetrized cross-spectrum. The work estimates compare fixed tilt, occupancy compensation, and the slope selected from the band-averaged matrix. Separate runs from the same collection are used to evaluate the last direction after fixing its slope. Band averages use equal weight per unit physical frequency. This same convention is used after frequency rescaling for the uniform-slowing reference.

For the candidate \(B=5.5\), \(P_R=0.65\), and \(0.5\)--\(2.0\,\mathrm{mHz}\) band, the archived model predictions for the saving are \(19.05\%\) (Newtonian), \(7.08\%\) (uniformly slowed Newtonian), and \(4.99\%\) (coupled). The time-scale fit uses the integrated autocorrelation of the right-well indicator. The uniform-slowing comparison applies only over the common resolved frequency band.

The acquisition estimate uses paired power spectra with locally flat Gaussian spectra and 3-hour, nonoverlapping Hann-windowed blocks. There are 16 band bins per block in the archived calculation. The calculation includes the correlation of spectral power between neighboring bins due to the window. Durations correspond to approximately \(80\%\) power with a two-sided \(95\%\) interval, at the indicated model contrasts. They are durations for each liquid.

\begin{center}\small
\begin{tabular}{@{}p{.44\linewidth}rr@{}}\hline
Contrast & Independent bins (h) & Hann window (h) \\\hline
\(S_{\rm N}-S_{\rm VE}>0\), reduction in saving & 27.4 & 52.2 \\
\(S_{\rm N}/2-S_{\rm VE}>0\), loss of more than half & 121.2 & 231.0 \\
\hline\end{tabular}
\end{center}

The estimates quantify the direct comparison of the two liquids. The model difference between uniform slowing and hidden-coordinate coupling is about two percentage points in the band, and the sampling uncertainty for that comparison also depends on the independently fitted rate multiplier. Actual record lengths can be updated from measured drift, calibrated forces, and empirical variability across runs. The separate \(B=2.1\) check in the archive is a zero-frequency model comparison.

\newpage
\section{S3. Finite-lag and one-period calculations}\label{sup:s3-finite-lag-and-one-period}

Online Resource 2 groups the additional calculations into \texttt{finite\_lag/} (Sec.~7) and \texttt{one\_period/} (Sec.~8 and Appendix). It also includes the two model helper programs \texttt{optical\_response.py} and \texttt{hidden\_coordinate\_response.py}, identical to the programs in \texttt{legacy/scripts/}. The following tables identify the fifteen additional scripts and the data or results they generate. Commands are run from the indicated directory in an extracted copy of Online Resource 2. Saved outputs must be moved aside before running scripts that create new files. The README gives the exact commands, including replay using the saved simulation projections.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.43\linewidth}>{\raggedright\arraybackslash}p{.51\linewidth}@{}}\hline
\textbf{Sec.~7 script} & \textbf{Calculation and output} \\\hline
\texttt{cycle\_bound.py} & Direct finite-volume response and tail bounds, \texttt{cycle\_bound.csv} (Eqs.~14--16, Table~4). \\
\texttt{finite\_lag\_check.py} & Independent positive-shift projection calculation, \texttt{finite\_lag\_check.csv}. \\
\texttt{uncertainty.py} & Deterministic matrix uncertainty sensitivity, stdout (Eq.~17). \\
\texttt{frequency\_choice.py} & Frequency-dependent margins, stdout (Sec.~7.3). \\
\texttt{edge\_plot.py} & Figure~3 and \texttt{cutoff\_comparison.csv}. \\
\texttt{track\_check.py} & Position-file counts and source checksums, \texttt{track\_check.csv}; requires five external MAT files. \\\hline
\end{tabular}
\end{center}

For example, from \texttt{finite\_lag/} run \texttt{python cycle\_bound.py > cycle\_bound.csv} and then \texttt{python finite\_lag\_check.py > finite\_lag\_check.csv} in a fresh working copy. These calculate model covariances, not independent laboratory measurements.

The five position files come from Zenodo v1, \url{https://doi.org/10.5281/zenodo.18715334}, at \texttt{Raw\_Data\_4\_bd/Potential/}.

Their exact basenames and SHA-256 checksums are in \texttt{track\_check.csv}. Extract those files into \texttt{external\_position\_data/} at the archive root. Run \texttt{python track\_check.py ../external\_position\_data} to check them. They are not redistributed in this ZIP.

\newpage
\textbf{S3. Finite-lag and one-period calculations (continued)}

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.43\linewidth}>{\raggedright\arraybackslash}p{.51\linewidth}@{}}\hline
\textbf{Sec.~8 and Appendix script} & \textbf{Calculation and output} \\\hline
\texttt{measurement.py} & Fixed integer weights, calibration and common model routines; imported by the following programs. \\
\texttt{certificate.py} & Directed-interval upper/lower bias certificates, stdout (Appendix). \\
\texttt{clock\_test.py} & Frictions, clock and calibration checks, \texttt{clock.csv} (Eqs.~19--20). \\
\texttt{path\_check.py} & Initial 8192 independent paths per condition, four \texttt{paths\_*.npz} files of projection summaries. \\
\texttt{extra\_trials.py} & A further 24576 independent paths per condition, four \texttt{extra\_*.npz} files. \\
\texttt{experiments.py} & Paired permutation tests (Table~5, \texttt{experiments.csv}) and public position-channel readout (\texttt{readout.csv}). \\
\texttt{budget.py} & Exploratory regrouping of adjacent 256-pair groups into 512-pair groups, \texttt{budget.csv}. \\
\texttt{contrast\_figure.py} & Figure~4 from \texttt{clock.csv}, \texttt{experiments.csv} and \texttt{budget.csv}. \\
\texttt{design\_check.py} & Weight design and independent kernel propagation, rejection counts, binomial intervals and pooled-ratio sampling errors, stdout. \\\hline
\end{tabular}
\end{center}

The eight NPZ files contain five summary quantities per simulated path, including the two weighted force projections and diagnostic averages, rather than the full time-stepped trajectories. Each of the four step-size/model conditions contains 32768 rows from disjoint seeds. Thus the supplied 131072 rows suffice to replay Table~5 without rerunning the path generator. Running \texttt{python design\_check.py} also reports the standard error of the pooled ratio by first-order propagation of the independent sample means from these arrays, with a check of disjoint seed ranges. From a fresh copy of \texttt{one\_period/}, first move aside \texttt{experiments.csv} and \texttt{budget.csv}, then run \texttt{python -c "import experiments; experiments.batches()"} and \texttt{python budget.py}. The separate \texttt{experiments.files()} function uses the five MAT inputs to reproduce the position-channel readout. Full path regeneration uses \texttt{python path\_check.py} followed by \texttt{python extra\_trials.py}; it is substantially more expensive and writes new NPZ files. The 512-pair groups reuse paths from the 256-pair groups. They are not additional independent trials. The projected-force statistic requires calibrated forces; a position-channel readout alone cannot determine the two-liquid work contrast.

\clearpage\endgroup

\end{document}